\documentclass[preprint,nopreprintline,12pt,number,sort&compress]{elsarticle}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,needspace}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,65,102}
\usepackage[unicode,bookmarksnumbered,colorlinks=true,allcolors=linkblue]{hyperref}
\hypersetup{pdftitle={Spectral gaps at a Maxwell point for coupled sub-Riemannian diffusions},
  pdfauthor={Haitian Liang},
  pdfsubject={Small-time spectrum of a pinned midpoint distribution},
  pdfkeywords={Maxwell point, sub-Riemannian diffusion, spectral gap,
  Poincare inequality, diffusion bridge, hypoellipticity}}
\biboptions{numbers,sort&compress}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\cE}{\mathcal E_T}
\newcommand{\cH}{\mathcal H}
\newcommand{\cX}{\mathcal X}
\newcommand{\cD}{\mathcal D}
\newcommand{\bmu}{\,d\mu_T}
\newcommand{\dd}{\,d}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\one}{\mathbf 1}
\newcommand{\av}{\mathcal A_T}
\newcommand{\HH}{\mathbb T_H}
\newcommand{\gap}{\lambda_1(T)}
\newcommand{\code}[1]{{\small\texttt{\detokenize{#1}}}}
\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\allowdisplaybreaks[1]

\begin{document}
\hypersetup{allcolors=linkblue}
\begin{frontmatter}
\title{Spectral gaps at a Maxwell point for coupled sub-Riemannian diffusions}

\author[nankai]{Haitian Liang\corref{corresponding}}
\ead{lianghaitian@mail.nankai.edu.cn}
\cortext[corresponding]{Corresponding author.}
\affiliation[nankai]{
  organization={Nankai University School of Mathematical Sciences},
  addressline={94~Weijin~Road, Nankai~District},
  city={Tianjin},
  postcode={300071},
  country={China}
}

\begin{abstract}
A Poincar\'e inequality bounds the variance of an observable by a
constant times the energy of its gradient. The reciprocal of the best constant is
the spectral gap of the associated operator.
Previous work describes the concentration of short diffusion bridges
near minimizing paths. When there are several minimizers, this alone
does not determine the energy needed to distinguish their midpoints. We consider a sub-Riemannian system of $n$ planar diffusions
coupled through their headings on the torus of the root lattice $A_{n-1}$. We prove the
classical Poincar\'e inequality for the joint distribution of positions
and headings at the midpoint of a bridge of duration $T$. Exactly $n$ minimizing paths join the
initial state to a symmetric Maxwell point. For each fixed $n\ge 3$ and
all sufficiently small $T>0$, the horizontal gradient is closable
and the spectral gap $\lambda_1(T)$ is positive with multiplicity
exactly $n-1$. We show that $T\log\lambda_1(T)\to-1/4$ as $T\downarrow0$.
Here $1/4$ is the least excess action needed to pass between two
minimizing midpoints. We use opposite endpoint variations
of Gaussian bridges and a commutator estimate to control the $L^2$
mass of test functions in the spatial tails. We give an abstract reduction for angular marginals
comparable to mixtures of wrapped Gaussians. We also prove a uniform
limit for directional correlations on the relaxation time scale.
The midpoint theorem, the abstract reduction and the correlation
limit have been formalized in Lean~4.
\end{abstract}
\end{frontmatter}
\clearpage

\section{Introduction}\label{s:intro}
Consider a particle that diffuses along its instantaneous heading while
the heading itself undergoes Brownian motion. Now couple $n$ such
particles by conserving the sum of their lifted angles. If the particles
return to their initial positions with a common prescribed change of
heading, several least-action histories may lead to the same observation.
How much horizontal energy is needed to distinguish these histories
by observing the system halfway through its motion?

We answer this question for a family in which the possible winding
numbers form a translate of the root lattice $A_{n-1}$. At the endpoint
considered here exactly one of the $n$ headings makes an extra turn
relative to the others along a minimizing path. Any index can carry that
turn. We prove that the resulting $n$ midpoint concentrations give
precisely $n-1$ slow directions, all with the same rate. In our
normalization the rate is $\exp\{-(1/4+o(1))/T\}$, independently of
the number of branches for each fixed $n$.

\subsection{Geometry, diffusion bridges and low eigenvalues}

The horizontal fields of a single position--direction pair occur in
geometric descriptions of perceptual completion and in hypoelliptic
models of image reconstruction \cite{CS,BDGR}. Rotating directions also
give a useful setting for the study of cut times and Maxwell strata
\cite{Sachkov}. The zero-sum constraint introduced here couples the
angular noises. It leaves the translational noises independent given
the angles. This distinction makes the model amenable to a conditional
Gaussian calculation even though its joint law does not factor.
Section~\ref{s:three} spells out the three-channel example and the
scope of this connection with orientation models.

At a cut point, the geometry of the set of minimizing midpoints enters
the heat kernel through the hinged energy. Barilari, Boscain and Neel
\cite{BBN} studied this relation in the sub-Riemannian setting.
Bailleul, Mesnager and Norris \cite{BMN} obtained Gaussian fluctuations
for small-time bridges in the regime of a unique minimizer off the cut
locus. Neel and Sacchelli \cite{NS} related localized heat-kernel
asymptotics to the limiting laws of bridges at the cut locus.
Our question involves the energy of functions that change between
different midpoint regions. Such functions can have most of their
gradient in sets whose probability vanishes in the small-time limit.

The connection between small eigenvalues and transitions among wells
is central to the potential-theoretic approach to metastability
\cite{BGK}. Local and interwell Poincar\'e inequalities can be combined
by decomposing the energy landscape \cite{MS}. Variance bounds for
mixtures give a related point of view \cite{Schlichting}. Two features
of the present problem require care. The reference density depends on
$T$ through a mixture of random, possibly ill-conditioned covariances.
Also, at a given angle the energy differentiates in just one direction
in each spatial plane. Even an exponentially small bound on the
probability of the exterior does not control the mass of a normalized
test function supported there.

\subsection{The model and the result}\label{s:model}
Write $P=I-\one\one^\top/n$, where $\one=(1,\ldots,1)^\top$, and put
\[
 H=P\R^n,\qquad \Lambda=H\cap\Z^n,\qquad
 \HH=H/\Lambda,\qquad v_i=Pe_i .
\]
Here $e_i$ are the coordinate vectors. Angles are measured in turns.
A state $z=([y],q)$ lies in
$\cX=\HH\times(\R^2)^n$, with $q=(q_1,\ldots,q_n)$.
For $u(a)=(\cos 2\pi a,\sin 2\pi a)$ let
$u^\perp(a)=(-\sin 2\pi a,\cos 2\pi a)$. Define
\begin{equation}\label{fields}
 V_i=\partial_{v_i},\qquad
 X_i=u(y_i)\cdot\nabla_{q_i},\qquad
 Y_i=u^\perp(y_i)\cdot\nabla_{q_i}.
\end{equation}
The horizontal family $\cH=(V_i,X_i)_{i=1}^n$ is understood with the
indicated indexing. The $v_i$ form a Parseval frame on $H$.
Let $B$ and $W'$ be independent standard $n$-dimensional Brownian
motions. The process on the cover solves
\begin{equation}\label{SDE}
 dy_s=P\dd B_s,\qquad dq_{i,s}=u(y_{i,s})\dd W'_{i,s}.
\end{equation}
Reducing the angle modulo $\Lambda$ gives the generator
$\tfrac12\sum_i(V_i^2+X_i^2)$. The factor $1/2$ fixes the time convention.

Start at $o=([0],0)$ and prescribe the endpoint
$z_*=([v_1],0)$ at time $T=2t$. Since $v_i-v_j=e_i-e_j\in\Lambda$,
all $v_i$ represent the same terminal angle. Denote by $\mu_T$ the
conditional law of the state at time $t$ obtained by shrinking
neighbourhoods of $z_*$ at time $T$. Proposition~\ref{pin} constructs
this law for every $T>0$. Both position and angle at the midpoint are
retained. In particular, $T$ is kept fixed in this conditioning limit.

For a smooth function $f$ compactly supported in the spatial variables,
write
\begin{equation}\label{form}
 M_T(f)=\int f^2\bmu,\qquad
 \cE(f)=\sum_{Z\in\cH}\int (Zf)^2\bmu .
\end{equation}
Define $\gap$ to be the greatest number $s$ for which
$s\Var_{\mu_T} f\le\cE(f)$ holds on this core. When the gradient is
closable, let $\cD_T$ be the domain of the closed form and define
\begin{equation}\label{minmax}
 \lambda_j(T)=\inf_{\substack{S\subset\cD_T\\ \dim S=j+1}}
       \ \sup_{0\ne f\in S}\frac{\cE(f)}{M_T(f)},\qquad j\ge0 .
\end{equation}
The constant mode is counted at index zero. We verify below that the
two definitions for $j=1$ agree.

\begin{theorem}\label{main}
Fix $n\ge3$. For all sufficiently small $T>0$ the horizontal gradient
is closable in $L^2(\mu_T)$ and the inequality
\begin{equation}\label{PI}
 \gap\Var_{\mu_T}f\le\cE(f)
\end{equation}
holds on $\cD_T$ with $\gap>0$. Every larger constant fails on a
smooth function of compact spatial support. Moreover,
\begin{equation}\label{low}
 \lambda_1(T)=\cdots=\lambda_{n-1}(T),\qquad
 \dim\ker(\mathcal L_T-\gap I)=n-1 ,
\end{equation}
where $\mathcal L_T$ is the nonnegative operator of the closed form.
For some $\delta>0$, the only positive weak eigenvalue at most
$\tfrac14\exp(-(1/4-\delta)/T)$ is $\gap$, which lies strictly below
that threshold. For each $\varepsilon>0$ and all sufficiently small
positive $T$,
\begin{equation}\label{two}
 e^{(-1/4-\varepsilon)/T}<\gap<e^{(-1/4+\varepsilon)/T}.
\end{equation}
In particular $T\log\lambda_{j(T)}(T)\to-1/4$ whenever
$1\le j(T)<n$ eventually.
\end{theorem}

The time threshold in \eqref{PI} is uniform over the entire core,
including tests whose supports grow as $T$ decreases. The energy
\eqref{form} acts on the state observed at one time. No gradient on a
space of bridge trajectories is used. The theorem fixes the logarithmic
rate and leaves its multiplicative prefactor open.

\subsection{Outline of the proof}
The midpoint action gives a geometric barrier of $1/4$
(Section~\ref{s:geom}). Section~\ref{s:red} proves a spectral reduction
for forms admitting an angular average. Its two inputs are a comparison
with wrapped Gaussians and control of the error made by averaging.
The first follows from the conditional covariance formula in
Section~\ref{s:law}. The main difficulty in the second is the
noncompact spatial variable. In Sections~\ref{s:opp} and~\ref{s:ext}
we vary a bridge at either endpoint in two opposite directions over a
time interval of length comparable to $(1+|q|^2)^{-1}$ in rescaled time.
This yields a weighted estimate for horizontal derivatives. A commutator
and a dilation then control all exterior tests. Section~\ref{s:inside}
constructs the average on a small spatial box and completes the proof.
The supplementary Lean development is described in Appendix~\ref{s:formal}.
\section{Minimizers and the midpoint barrier}\label{s:geom}

The metric on $\HH$ is induced by Euclidean length on $H$.
Throughout, $|q|^2=\sum_i|q_i|_2^2$ and $\|q\|_\infty$ is the largest
absolute coordinate in the $n$ spatial planes. For an absolutely
continuous horizontal curve on $[0,1]$, write its controls as
\[
 \dot y=a\in H,\qquad
 \dot q_i=b_i u(y_i),\qquad
 I=\tfrac12\int_0^1\big(|a|^2+|b|^2\big)\dd s.
\]
These controls have the minimum Euclidean norm among the controls in
the frame \eqref{fields}. The identity
\begin{equation}\label{bracket}
 [V_i,X_j]=2\pi(\delta_{ij}-1/n)Y_j
\end{equation}
shows that the horizontal bundle has rank $2n-1$ and step two.
The mixed brackets reflect the angular constraint.

\begin{proposition}\label{action}
The minimum action from $o$ to $z_*$ is $H_*=(1-1/n)/2$. Exactly $n$
curves attain it, namely $([s v_i],0)$, $1\le i\le n$. With
$h_i=v_i/2$, the corresponding angular midpoints have pairwise
distance $\ell=1/\sqrt2$ in $\HH$.
\end{proposition}
\begin{proof}
Any terminal lift is $b=z-\one/n$ for $z\in\Z^n$ with
$\sum_i z_i=1$. Hence $|b|^2=\sum_i z_i^2-1/n$. The minimum of
$\sum_i z_i^2$ is one, attained exactly by the $e_i$. Its next
possible value is at least three by parity. Cauchy--Schwarz gives
$I\ge |b|^2/2$, with equality precisely for constant angular speed
and zero translational control. The vector $h_i-h_j$ has coordinates
$1/2$ and $-1/2$ at $i,j$. A lattice translate cannot decrease
their absolute values. This proves the distance assertion.
\end{proof}

For a midpoint $x\in\cX$, let $U(x)$ be the least action from $o$
to $z_*$ among paths that pass through $x$ at time $1/2$.
For the angular variable put
\begin{equation}\label{potential}
 U_0([y])=\min_{k,l\in\Lambda}
 \big\{|y+k|^2+|v_1+l-y-k|^2\big\}.
\end{equation}
By applying Cauchy--Schwarz on each half we have
$U([y],q)\ge U_0([y])$ and $U([y],0)=U_0([y])$. Equality in the
second assertion follows from two affine angular segments.

\begin{proposition}\label{barrier}
For $i\ne j$, the infimum of $\sup_{s\in[0,1]}(U(\xi_s)-H_*)$
over continuous curves $\xi$ joining $([h_i],0)$ to $([h_j],0)$
equals $\ell^2/2=1/4$.
\end{proposition}
\begin{proof}
Writing $b=v_1+l$ and $x=y+k$ gives
\begin{equation}\label{complete}
 |x|^2+|b-x|^2=\tfrac12|b|^2+2|x-b/2|^2 .
\end{equation}
For a nonminimal lift the first term is at least $H_*+1$.
Thus $\{U_0<H_*+1/4\}$ is the union of the disjoint open balls of
radius $\ell/2$ about $[h_i]$. Projection of any joining curve to
$\HH$ gives the lower bound. In the opposite direction take
$\xi_s=([(1-s)h_i+sh_j],0)$. Using $v_i$ in the first half of the
segment and $v_j$ in the second bounds the excess by
$\min\{s^2,(1-s)^2\}$. The maximum is $1/4$.
\end{proof}

In particular the relevant cost is an excess action of a path
constrained at its midpoint. The cost of the first nonminimal terminal
winding is larger. This separation is important when we sum over the
terminal lifts.

\section{A spectral reduction by angular averaging}\label{s:red}

We give a reduction that separates the spectral argument from the
estimates on the diffusion. We say a positive factor $K_T\ge1$ is
subexponential if $T\log K_T\to0$ as $T\downarrow0$. Products and
finite sums of such factors are again subexponential. Below $C$ and
$N$ denote finite positive constants which can change between displays.
For the application they may depend on the fixed $n$.

Let $n\ge2$, let $Q$ be a flat torus and let $h_1,\ldots,h_n$ be points at pairwise
distance $\ell>0$. Let $m_{i,T}$ be the law of
$h_i+\sqrt{T/4}\,G$ modulo the lattice, with $G$ standard normal in
the covering Euclidean space, and let $m_T=n^{-1}\sum_i m_{i,T}$.
Denote the angular marginal of a probability $\mu_T$ on $Q\times F$
by $\nu_T$. We write $\widehat g(y,q)=g(y)$ for an angular lift.

\begin{theorem}\label{red}
Let $\cE$ be a closed, densely defined, nonnegative quadratic form
on $L^2(\mu_T)$ containing constants with zero energy. Suppose that a
group preserves the measure and the form. Assume that its action
descends under the angular projection to isometries of $Q$ acting
doubly transitively on the centres. Suppose also that the
following estimates hold for a common subexponential $K_T$.
\begin{enumerate}
\item The angular marginal satisfies
$K_T^{-1}m_T\le\nu_T\le K_Tm_T$. For every smooth angular $g$,
$\widehat g$ belongs to the domain and
$\cE(\widehat g)\le K_T\int|\nabla g|^2\dd m_T$.
\item There is a linear equivariant map $f\mapsto\av f=g$ from
an invariant form core to smooth angular functions such that
\begin{equation}\label{redinput}
 \|f-\widehat g\|_{L^2(\mu_T)}^2+
 \int|\nabla g|^2\dd m_T\le K_T\cE(f).
\end{equation}
\end{enumerate}
For all sufficiently small $T$, the first $n-1$ positive levels in
\eqref{minmax} coincide. Their common eigenspace has dimension $n-1$.
Their logarithmic rate is
$\lim_{T\downarrow0}T\log\gap=-\ell^2/2$. For some subexponential
$K'_T$, the spectral subspace below $1/K'_T$ consists exactly of
the constants and this eigenspace.
\end{theorem}

\begin{proof}
Write $m_i=m_{i,T}$ and $m=m_T$. For a smooth $g$ put
$c_i=\int g\dd m_i$ and $D_i=\int|\nabla g|^2\dd m_i$. We first prove
that for $0<T\le1$ there is a common constant $A$, independent of $T$,
such that
\begin{align}
 \int(g-c_i)^2\dd m_i&\le A D_i,\label{gaussvar}\\
 |c_i-c_j|^2&\le A e^{\ell^2/(2T)}(D_i+D_j).\label{pass}
\end{align}
Here a uniform bound in \eqref{gaussvar} suffices. We give a single
argument for the two estimates, to keep track of the exponent.

Choose lifts $a,b$ of the two centres at distance $d_{ij}$, where
$d_{ii}=0$ and $d_{ij}=\ell$ for $i\ne j$. Let $G,G'$ be independent
standard normal vectors. Put $\sigma=\sqrt{T/4}$ and, for $0\le s\le1$,
\[
 \begin{split}
 X_s&=\cos(\pi s/2)G+\sin(\pi s/2)G',\\
 Y_s&=-\sin(\pi s/2)G+\cos(\pi s/2)G',\\
 Z_s&=(1-s)a+sb+\sigma X_s .
 \end{split}
\]
At each $s$, $X_s$ and $Y_s$ are independent and standard normal.
In particular $\dot Z_s=b-a+(\pi/2)\sigma Y_s$ is independent of
$Z_s$. By Cauchy--Schwarz along the path and independence, with $g$
extended periodically,
\[
 \E |g(Z_0)-g(Z_1)|^2
 \le \int_0^1 \E|\dot Z_s|^2\,\E|\nabla g(Z_s)|^2\dd s .
\]
The first factor is uniformly bounded. For $a_s=(1-s)a+sb$,
\[
 \min\{|x-a|^2,|x-b|^2\}
 \le |x-a_s|^2+s(1-s)d_{ij}^2.
\]
Comparison of Gaussian densities, followed by projection, bounds the
law of $Z_s$ on $Q$ by $e^{d_{ij}^2/(2T)}(m_i+m_j)$. For $i=j$ the
left side of the preceding expectation bound is twice the variance.
For $i\ne j$ it dominates the squared difference of means. This proves
\eqref{gaussvar} and \eqref{pass}.

For $f$ in the core define $p(f)=(c_i)_{i=1}^n$ with $g=\av f$.
Jensen's inequality and the lower marginal bound give
\[
 \|p(f)\|_\infty^2\le nK_T\|\widehat g\|_2^2
 \le 2nK_T\big(\|f\|_2^2+K_T\cE(f)\big).
\]
Thus $p$ extends continuously in the form norm. A torus isometry
lifts to an affine isometry of its Euclidean cover. Its orthogonal
part preserves the standard Gaussian, so $p$ intertwines the given
action and the permutation of the centres. This identity passes to
the extension. By the upper marginal bound, \eqref{redinput} and
\eqref{gaussvar},
\begin{equation}\label{fast}
 \|f\|_2^2\le B_T\big(\|p(f)\|_\infty^2+\cE(f)\big),
 \qquad B_T=C K_T^2 ,
\end{equation}
where $C\ge1$ is fixed. Indeed,
$\|\widehat g\|_2^2\le K_T n^{-1}\sum_i(c_i^2+A D_i)$.
Similarly, by \eqref{pass},
\[
 |p_i(f)-p_j(f)|^2\le C K_T e^{\ell^2/(2T)}\cE(f).
\]
Both inequalities hold on the full form domain by continuity.
In particular $p(\one)$ is constant and nonzero by \eqref{fast}.
Subtracting the multiple of $\one$ that makes $p_1$ vanish and
using invariance of the energy under this subtraction gives
\begin{equation}\label{glo}
 \Var_{\mu_T} f\le C K_T^3 e^{\ell^2/(2T)}\cE(f).
\end{equation}
The zero eigenspace is consequently one-dimensional.

Set $\gamma_T=1/(4B_T)$. Every linear space with Rayleigh quotients
at most $\gamma_T$ has dimension at most $n$, by injectivity of $p$
on that space. Conversely, fix $0<u<\ell^2/2$ and choose
$\sqrt{u/2}<r<r'<\ell/2$. Smooth separation of closed sets gives
functions $\psi_i$ equal to one on the closed $r$-ball about $h_i$
and zero outside the $r'$-ball. For $g=\sum_i a_i\psi_i$, the
gradient vanishes on the open smaller balls and satisfies
$|\nabla g|^2\le C_u |a|^2$ everywhere. The $m$-mass outside their
union is at most
\[
 \PP(|G|\ge 2r/\sqrt T)
 \le e^{-u/T}\E\exp\{u|G|^2/(4r^2)\}.
\]
The expectation is finite. Each component puts at least half its
mass on its own smaller ball for small $T$. Thus
\[
 \|\widehat g\|_2^2\ge |a|^2/(2nK_T),\qquad
 \cE(\widehat g)\le C_u K_T e^{-u/T}|a|^2 .
\]
This gives $n$ trial directions with quotients at most
$s_T=C'_uK_T^2 e^{-u/T}<\gamma_T$ for sufficiently small $T$.

We explain why these estimates give actual eigenvectors, even without
compactness of the embedding. Minimize successively on the unit sphere
orthogonal in $L^2$ to the modes already found. Until $n$ modes have
been obtained, a nonzero trial direction survives these constraints,
so the infimum $\rho$ is at most $s_T$. From a minimizing sequence
$(f_k)$ extract a subsequence for which $p(f_k)$ converges. On the
constrained space $R(f)=\cE(f)-\rho\|f\|_2^2$ is a nonnegative
quadratic form. The parallelogram identity yields
\[
 R(f_k-f_l)\le 2R(f_k)+2R(f_l)\longrightarrow0 .
\]
Applying \eqref{fast} to $f_k-f_l$ and absorbing
$B_T\rho\le1/4$ gives convergence in the form norm. The minimizer
satisfies the weak eigenvalue equation on the constrained space,
and on the preceding modes by orthogonality. The min--max principle
identifies the successive values. A nonzero vector perpendicular to
all $n$ modes with quotient at most $\gamma_T$ would give an
$(n+1)$-dimensional trial space, a contradiction. This orthogonal
complement reduces the operator and its spectrum lies in
$[\gamma_T,\infty)$. This proves the spectral assertion with
$K'_T=4B_T$.

The restriction of $p$ to the resulting $n$-dimensional space is an
isomorphism onto $\R^n$. In these coordinates the operator commutes
with the induced permutations. Double transitivity makes all diagonal
entries equal and all off-diagonal entries equal. The kernel is the
line spanned by $\one$, so the matrix has the form
\begin{equation}\label{graph}
 \gap\big(I-\one\one^\top/n\big).
\end{equation}
In particular the gap has multiplicity exactly $n-1$. Finally
\eqref{glo} and the trial bound give
\[
 (C K_T^3)^{-1} e^{-\ell^2/(2T)}
 \le \gap\le C'_u K_T^2 e^{-u/T}.
\]
Taking logarithms and letting $u\uparrow\ell^2/2$ proves the limit.
\end{proof}

The reduction uses two distinct estimates. The passage between
centres costs $e^{\ell^2/(2T)}$ in \eqref{pass}. The bound on the
kernel of $p$ in \eqref{fast} uses only the cost of averaging within
a branch. The next sections prove the necessary estimates for
\eqref{SDE}.
\section{The pinned law and the angular marginal}\label{s:law}

\subsection{A conditional Gaussian formula}
For lifts $a,b\in H$ let $\beta$ be a standard Brownian bridge in $H$
on $[0,1]$, with covariance $(s\wedge r-sr)P$ in ambient coordinates.
For a leg of duration $t$, set
\begin{align}
 \theta_s&=(1-s)a+sb+\sqrt t\,\beta_s,\qquad U_i(s)=u(\theta_{s,i}),\nonumber\\
 A_i&=\int_0^1 U_i(s)U_i(s)^\top\dd s,\qquad D_i=\det A_i .
 \label{cov}
\end{align}
Given the angle path, the planar increments in \eqref{SDE} are
independent centred Gaussians of covariance $tA_i$. Indeed, the
integrands become deterministic for the independent spatial noises,
and this covariance follows first for step functions and then by
the It\^o isometry. Write
\begin{equation}\label{profile}
 \begin{aligned}
 L_i&=\frac{q_i^\top A_i^{-1}q_i}{2t},\qquad
 W=(2\pi t)^{-n}\prod_i D_i^{-1/2}\exp\Big(-\sum_i L_i\Big),\\
 F_t(a,b,q)&=\E W .
 \end{aligned}
\end{equation}
The following uniform estimate justifies the inverses and the
conditional density formula.

\begin{lemma}\label{det}
Uniformly in both lifts and all sufficiently small $t>0$,
$\E\exp(c_n t/D_i)\le C_n$ for every $i$.
\end{lemma}
\begin{proof}
Write $\sigma^2=(2\pi)^2(1-1/n)t\le1$. The phase of one block is an affine function plus $\sigma$ times a scalar standard bridge.
Writing $\phi_s$ for this phase and expanding $\det A_i$ gives
\[
 D=\tfrac12\int_0^1\!\!\int_0^1\sin^2(\phi_s-\phi_r)\dd s\dd r .
\]
For $G\sim N(m,d)$, $0\le d\le1$, one has
$\E\sin^2G=(1-e^{-2d})/2+e^{-2d}\sin^2m\ge c(d+\sin^2m)$.
The Lipschitz bound for sine and the fourth Gaussian moment give
$\E\sin^4G\le C(d+\sin^2m)^2$. Here $d=\sigma^2|s-r|(1-|s-r|)$.
Integration and the triangle inequality in $L^2$ show $\E D\ge c\sigma^2$ and
$\E D^2\le C(\E D)^2$. Cauchy--Schwarz on $\{D\ge\E D/2\}$ gives
$\E e^{-D/\sigma^2}\le e^{-c_0}$ for some $c_0>0$.

Condition on the mesh values of a subdivision into $m=2^j$ equal parts. Let $D^{(k)}$ be the determinant of the covariance obtained by
averaging $U_iU_i^\top$ on the $k$th subinterval. All these
covariances have trace one. The determinant is concave on this
convex set by the formula $A_{11}(1-A_{11})-A_{12}^2$.
The full covariance is the average of the subinterval covariances.
Conditionally on the mesh, the residual bridges are independent and
have variance scale $\sigma^2/m$. The preceding estimate is uniform
in their new affine parts. Hence
\[
 \E e^{-m^2D/\sigma^2}\le
 \E\prod_{k=1}^m e^{-m D^{(k)}/\sigma^2}\le e^{-c_0m}.
\]
It follows that $\PP(D\le c_0\sigma^2/(2m))\le e^{-c_0m/2}$. On $m\le c_0\sigma^2/(2D)<2m$ the quantity
$\exp(c_0^2\sigma^2/(16D))$ is at most $\exp(c_0m/4)$.
Summation over dyadic $m$ and addition of the bounded part below
one give the required moment. The tail estimate also excludes
$D=0$ almost surely. For a fixed larger $t$ the same proof starts at
the first dyadic $m$ such that $\sigma^2/m\le1$. In particular the
negative moments needed below are finite, uniformly over both angular
endpoints at that $t$.
\end{proof}

\begin{proposition}\label{pin}
For each $T=2t>0$ the midpoint law obtained by conditioning at $z_*$
has a continuous, strictly positive density with respect to quotient
volume $\dd y$ and spatial Lebesgue measure $\dd q$. More precisely,
put $m=n-1$ and
\begin{equation}\label{kernel}
 p_t(a,b,q)=(2\pi t)^{-m/2}\sum_{k\in\Lambda}
  e^{-|b+k-a|^2/(2t)}F_t(a,b+k,q).
\end{equation}
Then
\begin{equation}\label{density}
 \dd\mu_T=Z_T^{-1}w_T(y,q)\dd y\dd q,\qquad
 w_T(y,q)=p_t(0,y,q)\,p_t(y,v_1,-q),
\end{equation}
where $Z_T$ is the integral of $w_T$. The same law is obtained using
any lift $v_i$. The conditional probabilities converge on every
measurable midpoint event.
\end{proposition}
\begin{proof}
The lifted angular increment has density
$(2\pi t)^{-m/2}\exp(-|b-a|^2/(2t))$ on $H$. Subtracting its linear
interpolation from the angular path leaves an independent bridge.
Thus conditioning on the lift and summing the lifts gives
\eqref{kernel}. Simultaneously translating both angular arguments of
$F_t$ by a lattice vector leaves it unchanged. This proves independence
of the representatives in \eqref{kernel}.

Each $A_i$ has trace one, hence $A_i\le I$ and $L_i\ge |q_i|^2/(2t)$.
By Lemma~\ref{det} and H\"older's inequality the random product of
inverse square roots of determinants is bounded in $L^2$ uniformly
in the lifts at fixed $t$. Along a convergent sequence of parameters
the covariance entries converge pathwise. The limiting matrices are
invertible almost surely, so uniform integrability gives continuity of
$F_t$. The lattice sum converges locally uniformly. On compact sets of
angular representatives its density is bounded by
$C_t e^{-|q|^2/(2t)}$. Positivity follows from \eqref{profile}.

Let $S$ be a measurable midpoint event. For a terminal point $z$ set
\[
 H_S(z)=\int_S p_t(o,x)\,p_t(x,z)\dd x,
\]
using state arguments for \eqref{kernel} with the appropriate spatial
displacement. The Markov property follows by splitting the driving
Brownian increments at $t$. The bound just proved and dominated
convergence give continuity of $H_S$, with $H_{\cX}>0$. Conditioning
on a projected ball about $z_*$ of radius $\eta$ gives the quotient
of the two integrals of $H_S$ and $H_{\cX}$ over the ball. Its
denominator is positive and the quotient tends to
$H_S(z_*)/H_{\cX}(z_*)$ as $\eta\downarrow0$. This identifies a
unique measure and proves \eqref{density}.
\end{proof}

\subsection{Posterior bounds uniform over the lifts}\label{s:posterior}
For all subsequent estimates $t$ is sufficiently small. Write
$R=1+|q|^2$ and $\langle B\rangle=\E(WB)/\E W$ at fixed $a,b,q,t$.

\begin{lemma}\label{post}
For a suitable $\rho>0$ let $S=\sum_i(L_i+\rho t/D_i)$. Uniformly in the lifts,
\begin{equation}\label{mom}
 \langle e^S\rangle\le e^{CR/t^2},\qquad
 \langle(1+S)^2\rangle\le C R^2/t^4 .
\end{equation}
\end{lemma}
\begin{proof}
Since $\tr A_i=1$, the operator norm $\|A_i^{-1}\|\le D_i^{-1}$.
By Lemma~\ref{det}, $\E D_i^{-1}\le C/t$. Dropping the determinant factors, all at least one, and applying Jensen gives
\[
 \E W\ge (2\pi t)^{-n}\exp\big(-C|q|^2/t^2\big).
\]
In $We^S$ the Gaussian actions cancel. Since $D^{-1/2}\le C_\rho t^{-1/2}e^{\rho t/D}$, H\"older with $n$ factors and $2n\rho<c_n$ bounds
$\E(We^S)\le C(2\pi t)^{-n}t^{-n/2}$. This proves the first inequality. For $x,B\ge0$,
$(1+x)^2\le 2(1+B)^2+8e^{x-B}$, by considering $x\le B$ and $x>B$ separately. Use $B=CR/t^2$ to obtain the second inequality.
\end{proof}

In particular the proof and the pointwise lower bound on $L_i$ imply
\begin{equation}\label{boundsF}
 c\,t^{-n}e^{-C|q|^2/t^2}\le F_t(a,b,q)
       \le C t^{-3n/2}e^{-|q|^2/(2t)}.
\end{equation}
All estimates are uniform over $a,b$. They do not require independence
among the angular coordinates.

\subsection{Shortening the windings}\label{s:wind}

The next comparison holds on the whole angular torus. Here and below
$B_s=\{q:\|q\|_\infty<s\}$ and $d=2n$. In Theorem~\ref{red} take
$Q=\HH$ and centres $[h_i]$.

\begin{lemma}\label{ang}
For some $C,N$ depending only on $n$, we have
\begin{equation}\label{sand}
 C^{-1}t^N m_T\le\nu_T\le Ct^{-N}m_T,\qquad
 \nu_T(\dd y)\one_{B_t}(q)\dd q\le Ct^{-N}\mu_T(\dd y,\dd q).
\end{equation}
\end{lemma}
\begin{proof}
For every pair of legs, \eqref{boundsF} bounds the integral in $q$ of
the product of the two spatial profiles between $c$ and $Ct^{-2n}$.
For the lower bound integrate on $B_t$, of volume $(2t)^{2n}$.
On that same box the product is at least $ct^{-2n}$ pointwise.
Comparing term by term in the two winding sums proves the second
inequality of \eqref{sand}.

It remains to compare the angular weights alone. Unfold the first
winding to $H$ and write $b\in v_1+\Lambda$ for the total lift.
Up to a common factor the resulting integral of a nonnegative
periodic function $g$ is $\sum_b I_b(g)$, where
\[
 I_b(g)=\int_H g(y)e^{-(|y|^2+|b-y|^2)/(2t)}\dd y .
\]
For $b=v_i$, \eqref{complete} gives
$I_{v_i}(g)=e^{-H_*/T}(\pi t)^{m/2}m_{i,T}(g)$ since $t/2=T/4$.
To estimate all the other terms write $b=z-\one/n$ as in
Proposition~\ref{action}. Choose a maximal coordinate $z_j$,
set $r=z-e_j\in\Lambda$ and let $k=z_j-1\ge0$. Then
\begin{equation}\label{shorten}
 \big(|y|^2-|y-r|^2\big)
 +\big(|b-y|^2-|v_j-y|^2\big)=2k .
\end{equation}
Where the second difference is at least $k$, compare directly with
$I_{v_j}$. On the remaining set the first difference is at least
$k$ and the change of variable $y\mapsto y-r$ makes the same
comparison. Thus $I_b(g)\le2e^{-k/(2t)} I_{v_j}(g)$.
The number of $z$ with given $k$ grows at most polynomially, since
$\sum_i z_i=1$ and $z_i\le k+1$ bound every $|z_i|$ by $n(k+1)$.
The resulting series is bounded uniformly for $t\le1$.
The sum of the minimal contributions is also a lower bound.
Including the spatial factors and normalizing by the case $g=1$
proves the first assertion.
\end{proof}

The choice of an average over a small spatial box in
Section~\ref{s:inside} will use the second comparison. Its volume
cost is a power of $t$, which does not affect the logarithmic rate.
\section{Opposite endpoint variations}\label{s:opp}

The spatial likelihood in \eqref{profile} varies rapidly in the
transverse direction when a covariance block has a small determinant.
We first compare the geometric mean of two perturbed likelihoods
with the original likelihood. Perturbing over a shorter time interval
for large $|q|$ will keep the final error linear in $R=1+|q|^2$.
This is the growth needed in Section~\ref{s:ext}.

\subsection{A dyadic variation at either endpoint}
Consider a single leg in \eqref{profile}. Keep $q$ fixed and choose $m\ge0$ with $R\le 2^m\le 2R$. Write
$\tau=2^{-m}$ and $d(s)=s$ at the initial end, $d(s)=1-s$ at the final end. For an angular displacement $h v_i$ at that end put
\[
 r(s)=(1-2^m d(s))_+,\qquad \eta(s)=r(s)-(1-d(s)).
\]
The linear interpolation changes by $h(1-d(s))v_i$. To change the whole path by $h r v_i$, translate coordinate $i$ of the independent scalar bridges before projection by $(h/\sqrt t)\eta$.

In the binary bridge construction, each midpoint is the mean of its parents plus the square root of the interval length times a fresh $N(0,1/4)$ variable. Only the $m$ nested intervals adjacent to the selected endpoint are used. At depth $j<m$ translate that midpoint variable by $-c_j/2$ with $c_j=2^{j/2}h/\sqrt t$. The resulting piecewise linear correction is exactly $(h/\sqrt t)\eta$. Indeed the midpoint correction relative to the interpolating line is $-h/(2\sqrt t)$ at each of those nodes. At depth $m$ the correction is affine on every remaining interval.

The construction is also valid for $m=0$, in which case no
midpoint noise is moved. Denote the resulting transformations by $U_{\pm}$ and the product Gaussian law by $\mathbb P$. The likelihoods $B_\pm$ satisfy
\begin{equation}\label{shift}
 \E[B_\pm G(U_\pm)]=\E G,\qquad
 B_+ B_-=\exp\big(-(2^m-1)h^2/t\big).
\end{equation}
Indeed, a shift by $-c/2$ has density ratio $\exp(2cx-c^2/2)$ evaluated at the old variable $x$. Opposite signs cancel the linear terms. The projection sends $e_i$ to $v_i$, so this single construction couples all the blocks.

\subsection{Opposite changes of a covariance block}
For a nonnegative quantity $d$ and its perturbed values $a,b$ write $\mathcal P_e(d,a,b)$ if
\[
 (a-d)^2\le e(d+a),\qquad (b-d)^2\le e(d+b),\qquad
 |a+b-2d|\le e .
\]
The relation is preserved under positive scaling of all four entries and under integration. For example, integrate $|a-d|\le\sqrt{e(d+a)}$ and apply Cauchy--Schwarz. It is also monotone in the error $e$.

\begin{lemma}\label{block}
Consider a block with continuous phase $\phi$ and the two phases $\phi\pm p$. Assume all three covariance matrices are positive definite. Write $D,D_\pm$ for the determinants and $L,L_\pm$ for the actions at fixed $q_i$. Put $e=8\int_0^1 p(s)^2\dd s$. Then
\[
 \mathcal P_e(D,D_+,D_-),\qquad
 \mathcal P_{eL}(DL,D_+L_+,D_-L_-).
\]
If $16e\le D$, then $L_++L_--2L\le26eL/D$.
\end{lemma}
\begin{proof}
For $r=x\cos\phi+y\sin\phi$ and $r_\pm$ at $\phi\pm p$, put
$c=-x\sin\phi+y\cos\phi$. Then $r_\pm=r\cos p\pm c\sin p$ and $r^2+c^2=x^2+y^2$. Consequently
\[
 (r_\pm-r)^2\le 2(x^2+y^2)p^2,\qquad
 r_+^2+r_-^2-2r^2=2(c^2-r^2)\sin^2p.
\]
The bound $(r_\pm+r)^2\le 2(r_\pm^2+r^2)$ now gives $\mathcal P_{4(x^2+y^2)p^2}(r^2,r_+^2,r_-^2)$. Apply this first to the two-time determinant formula in Lemma~\ref{det} with $(x,y)=(0,1)$ and perturbation $p(s)-p(r)$. Use $(p(s)-p(r))^2\le 2(p(s)^2+p(r)^2)$ to get the determinant assertion. Next take $(x,y)=(-q_{i,2},q_{i,1})$. The integral of $r^2/(2t)$ equals $DL$ by the adjugate formula. Since $|q_i|_2^2/(2t)\le L$, this gives the second assertion.

Here are the details of division. If $(a-d)^2\le e(d+a)$ and $16e\le d$, then $d/2\le a\le 2d$ and $(a-d)^2\le3ed$. Apply this also to $dL,a\ell$ with error $eL$, where $a=D_\pm$, $\ell=L_\pm$ and $d=D$. We obtain
\[
 \left|d\ell-a\ell+(a-d)L\right|
 \le \frac{|a-d|}{a}\left(|a\ell-dL|+|a-d|L\right)\le12eL.
\]
Adding the inequalities for both signs and using the two second-difference estimates gives $d(L_++L_--2L)\le (24+1+1)eL$. For the perturbed paths, positivity of all three determinants holds on a common full-measure set by \eqref{shift} and Lemma~\ref{det}.
\end{proof}

\subsection{Integrating the likelihood comparison}
For the $i$th block let $W_i=(2\pi t\sqrt{D_i})^{-1}e^{-L_i}$. With the notation of Lemma~\ref{block}, $\sqrt{D_+D_-}\le D+e/2\le D\exp(e/D)$. Hence
\begin{equation}\label{blockW}
  e^{-K}W_i^2\le W_{i,+}W_{i,-}
  \quad\text{if}\quad 32e(1+L_i)\le K D_i,\quad K\le1.
\end{equation}
For angular motion, $p(s)=2\pi h(v_j)_i r(s)$ gives $e\le 8(2\pi)^2h^2/R$. For spatial motion write $q_i\mapsto q_i\pm h\xi_i$ with $|\xi_i|_2\le1$. The determinant stays fixed and $L_{i,+}+L_{i,-}-2L_i\le h^2/(tD_i)$. Thus \eqref{blockW} holds in this case if $h^2\le KtD_i$.

Put $c=8(2\pi)^2$, $A=((32c+1)/\rho+2)h^2/t^2$ and
\[
 K=A\left(R+\frac{(1+S)^2}{R}\right),\qquad K_* =nK+AR .
\]
This choice works for all coordinates. Indeed $a_i=\rho t/D_i$ satisfies
$a_i(1+L_i)\le(1+S)^2$ and $a_i\le R+(1+S)^2/R$. Also $(2^m-1)h^2/t\le AR$. With $W_\pm$ evaluated at the displaced endpoints and the translated paths, put $Y=B_+ W_+$ and $Z=B_- W_-$. For spatial motion use identity transports. Whenever $K_*\le1$, \eqref{shift} and \eqref{blockW} give $e^{-K_*} W^2\le YZ$.

\begin{lemma}\label{affinity}
Let $F_{t,+},F_{t,-}$ be the profiles obtained by moving either
angular endpoint by $\pm hv_j$ while keeping the other endpoint fixed,
or by replacing the spatial displacement by $q\pm h\xi$, with
$|\xi_i|_2\le1$ for all $i$. Then, uniformly in both angular lifts,
\[
 (1-C_n h^2 R/t^6)F_t\le\sqrt{F_{t,+}F_{t,-}} .
\]
\end{lemma}
\begin{proof}
Almost surely $(1-K_*)W\le\sqrt{YZ}$, since the left side is nonpositive when $K_*\ge1$. By \eqref{shift}, $\E Y=F_{t,+}$ and $\E Z=F_{t,-}$.
Cauchy--Schwarz therefore bounds $\E\sqrt{YZ}$ by the geometric mean
of the perturbed profiles. It remains to check that $\E[K_*W]\le C_n h^2 R\,t^{-6}\E W$. To see the power of $t$ explicitly, write $A=C_0 h^2/t^2$ and bound $\langle(1+S)^2\rangle$ by $C_1R^2/t^4$. Then
\[
 \langle K_*\rangle
 \le C_0 h^2 t^{-2}\big((n+1)R+nC_1 R t^{-4}\big)
 \le C_0(n+1+nC_1)h^2 R t^{-6}.
\]
The dyadic depth $m$ is chosen at fixed $q$ before averaging. The resulting bound is uniform and uses no measurable selection of translations.
\end{proof}

For nonnegative $X,Y,Z$ the bound $(1-d)X\le\sqrt{YZ}$ is equivalent, for $Y,Z>0$, to
\[
 2|ab|(1-d)X\le a^2Y+b^2 Z \quad(a,b\in\R).
\]
Take $a=\sqrt Z$, $b=\sqrt Y$ for the reverse implication. For products the errors add, by $(1-d)(1-d')\ge1-d-d'$ if $d+d'\le1$. The other case follows from nonnegativity.

\subsection{A horizontal integral inequality}\label{s:weak}
Write $\Phi_h$ for the flow of any one field $Z\in\cH$. In a sector with total lifted displacement $e=v_1+k$, $k\in\Lambda$, set $x=y-e/2$. Up to a sector constant, the unfolded weight is
\[
 w_e(y,q)=e^{-|x|^2/t}F_t(0,y,q)F_t(y,e,q).
\]
The omitted multiplier is $e^{-|e|^2/(4t)}$ times a common constant. The sign of $q$ in the second leg drops out by evenness. Under $\Phi_{\pm h}$ the geometric mean of the two angular Gaussian factors, divided by the original factor, is $1$ for $X_i$ and $e^{-h^2|v_i|^2/t}$ for $V_i$. Therefore, for $L=C_n'/t^6\ge1$, Lemma~\ref{affinity} gives
\[
 (1-Lh^2R)w_e\le\sqrt{(w_e\circ\Phi_h)(w_e\circ\Phi_{-h})}.
\]
The angular factor adds an error at most $h^2/t$ because $1-e^{-a}\le a$ for $a\ge0$. Apply the preceding scalar inequality with $a=A(z)$, $b=B(z)$, $z=([y],q)$. Each flow preserves flat volume on the cover. Change variables in the two squares, use $2|AB|\le A^2+B^2$ in the error, sum over the sectors, and normalize. This gives, for all smooth spatially compact $A,B$,
\[
 2\int AB\bmu\le\int\big[(A\circ\Phi_{-h})^2+(B\circ\Phi_h)^2
                      + L h^2 R(A^2+B^2)\big]\bmu .
\]

\begin{proposition}\label{weak}
For smooth spatially compact $F,G$ and $Z\in\cH$,
\[
 \int Q_Z(F,G)\bmu\ge0,\qquad
 Q_Z(F,G)=(ZF)^2-2FZG+G^2+2LRF^2.
\]
\end{proposition}
\begin{proof}
Set $h=2s$, $F_\pm=F\circ\Phi_{\pm s}$, $G_\pm=G\circ\Phi_{\pm s}$, $A=F_++sG_+$, $B=F_--sG_-$. The translated squares minus $2AB$ equal
\[
 (F_+-F_-)^2-2s(F_++F_-)(G_+-G_-)+s^2(G_++G_-)^2.
\]
Divide by $4s^2$ and let $s\to0$. The error term tends to $2LRF^2$. Both central quotients are uniformly bounded by the corresponding first derivative bounds. For $|s|\le1$ the translates have common compact spatial support, and the angular quotient is compact. Dominated convergence gives the assertion.
\end{proof}

\subsection{Closability of the horizontal gradient}
Fix a time for which Proposition~\ref{weak} holds. Write $\mathsf H=L^2(\mu_T)$ and $\mathsf D$ for the smooth spatially compact test class. In the Hilbert product of $1+2n$ copies of $\mathsf H$, let
\[
 \mathsf J=\overline{\{(f,(Zf)_{Z\in\cH}) : f\in\mathsf D\}} .
\]
Let $\pi_0$ denote projection onto the value component and $\pi_Z$ projection onto the $Z$-derivative component.

\begin{proposition}\label{closed}
The restriction of $\pi_0$ to $\mathsf J$ is injective. Thus $\mathsf J$ is a closed graph and the energy on its domain is the sum of the squared norms of its derivative components.
\end{proposition}
\begin{proof}
Take $v\in\mathsf J$ with $\pi_0v=0$, fix $Z\in\cH$, and take $w\in\mathsf D$. Apply Proposition~\ref{weak} with $F=Zw$, $G=f$. The derivative $Zw$ belongs to the core. Thus
\[
 2\langle Zw,Zf\rangle_{\mathsf H}\le B(w,Z)+\|f\|_{\mathsf H}^2,
 \qquad
 B(w,Z)=\int\big((Z^2w)^2+2LR(Zw)^2\big)\bmu .
\]
This holds for every $f\in\mathsf D$. The right side involves no derivative of $f$. Since both sides are continuous functions of the graph coordinates, the estimate extends to every element of $\mathsf J$. Applying it to $cv$ for all real $c$ gives
\[
 2c\langle Zw,\pi_Zv\rangle_{\mathsf H}\le B(w,Z).
\]
Thus $\pi_Zv$ is orthogonal to every $Zw$. It is a limit of such vectors, hence it vanishes. This applies to each $Z$ and proves $v=0$.
\end{proof}

Since $\mu_T$ is a finite Radon measure with positive density, the
smooth core is dense in $L^2(\mu_T)$. The graph above therefore
defines a densely defined closed form. By the representation theorem
for closed forms its operator $\mathcal L_T$ is nonnegative and
self-adjoint. In particular a weak eigenvector at $\lambda$ is exactly
a nonzero vector $f\in\cD_T$ satisfying
$\cE(f,g)=\lambda\langle f,g\rangle_{L^2(\mu_T)}$ for all
$g\in\cD_T$, where $\cE(f,g)$ denotes polarization. For smooth
angular $g$, spatial cutoffs $\chi(q/k)$, with $\chi=1$ near zero,
show that $\widehat g\in\cD_T$ and
\begin{equation}\label{angenergy}
 \cE(\widehat g)=\int_{\HH}|\nabla g|^2\dd\nu_T .
\end{equation}
Indeed, the spatial derivative of the cutoff is $O(k^{-1})$ and
$\sum_i v_iv_i^\top=P$. This also proves that the constants belong
to the domain with zero energy.

\section{An exterior estimate from the commutator}\label{s:ext}

\begin{proposition}\label{exterior}
For all sufficiently small $t=T/2$ and every smooth spatially compact
test vanishing on $B_1$,
\begin{equation}\label{dir}
 M_T(f)\le C_n t^{-5}\cE(f).
\end{equation}
The constants and the time threshold are independent of the radius
of the support.
\end{proposition}

The proof uses the same derivative in two ways. A commutator recovers
the derivative of $f^2/R$ under a spatial dilation and bounds its
integral from above. The decrease of every conditional Gaussian
density along rays bounds that integral from below.

\subsection{Recovering spatial dilation}
Write $M=M_T(f)$ and $E=\cE(f)$. Set $g=R^{-1/2}$ and $F=gf$. For each $i$, abbreviate $V=V_i$, $X=X_i$, $Y=Y_i$, $a=q_i\cdot u(y_i)$ and $b=q_i\cdot u^\perp(y_i)$. Put $\kappa=2\pi(1-1/n)\ge1$. The identities
\[
 [V,X]=\kappa Y,\qquad Vb=-\kappa a,\qquad Xb=Vg=0,
 \qquad Xg=-ag/R
\]
hold on the smooth core. Symmetry of the second Fr\'echet derivative cancels the mixed derivative terms. The remaining derivative is that of the moving frame.

\begin{proposition}\label{rad}
For all smooth spatially compact $f$ one has
\begin{equation}\label{euler}
 J=\int q\cdot\nabla_q(f^2/R)\bmu\le 16nM+16L E .
\end{equation}
\end{proposition}
\begin{proof}
In Proposition~\ref{weak} take $G_V=LbgXf$ and $G_X=-LbgVf$. Write $x=Xf$, $v=Vf$, $\alpha=a/R$, $\beta=b/R$, and $\mathcal Q_i=Q_V(F,G_V)+Q_X(F,G_X)$. Expanding the two products and applying the commutator identity gives
\begin{align*}
 \mathcal Q_i+2\kappa Lg^2 f(ax+bYf)
   ={}&(gv)^2+g^2(x-\alpha f)^2+(Lbg)^2(x^2+v^2)\\
     &+4Lf^2+4\kappa L\alpha fx-2L\alpha\beta fv .
\end{align*}
Since $|a|,|b|\le\sqrt R$, the quantities $g,|\alpha|,|\beta|,|bg|$ are at most one. Bound the mixed terms by $2\kappa L(f^2+x^2)+L(f^2+v^2)$, and the second square by $2x^2+2f^2$. Using $L,\kappa\ge1$, the right side is at most
\[
 \kappa L\big(16 f^2+16L(v^2+x^2)\big).
\]
The vector identity $\sum_i(a_iX_i+b_iY_i)=q\cdot\nabla_q$ now uses the unscaled projections $a_i,b_i$ in each plane. Moreover,
\[
 q\cdot\nabla_q(f^2/R)=2g^2 f\,q\cdot\nabla_q f-2|q|^2 f^2/R^2 .
\]
Sum over $i$, drop the last nonpositive term, integrate, and use $\int\mathcal Q_i\bmu\ge0$. Division by $\kappa L$ yields \eqref{euler}.
\end{proof}
The bound holds for every test with a common $L$ at fixed $n,T$. The weights in the two choices of $G$ keep the $L^2$ costs proportional to the original horizontal energy.

\subsection{Radial coercivity and the exterior estimate}
We prove the radial lower bound by dilation so that no spatial score estimate is required. Put $d=2n$. For $0<a\le1$ and every nonnegative measurable $G$ the Gaussian action in each leg gives
\begin{equation}\label{dil}
 \int e^{(1-a^2)|q|^2/t}G(y,aq)\bmu
 \le a^{-d}\int G(y,q)\bmu .
\end{equation}
Indeed $A_i\le I_2$ implies that $W(q)/W(aq)\le e^{-(1-a^2)|q|^2/(2t)}$. Average over the bridges, sum with the unchanged angular weights, multiply the two estimates and change variables.

Suppose now that $f$ vanishes on the open unit ball in the maximum norm. Take $G=f^2/R$. Wherever $f(y,aq)\ne0$ one has $|aq|^2\ge1$ and $1+|aq|^2\le2|q|^2$. Since $T=2t$,
\[
 e^{(1-a^2)|q|^2/t}\,G(y,aq)
 \ge G(y,aq)+(1-a)f(y,aq)^2/T .
\]
Thus the function
\[
 a\longmapsto a^d\int \big(G(y,aq)+(1-a)f(y,aq)^2/T\big)\bmu
\]
has a maximum at the right endpoint $a=1$. Differentiation from the left is legitimate because for $1/2<a<3/2$ the tests and their derivatives are supported on a common compact set. Its derivative at $1$ is nonnegative. We obtain
\[
 M/T \le J+d\int G\bmu\le J+dM,\qquad M\le 4t J\quad (dT\le1/2).
\]
In particular this bound applies to every exterior test, with the same time threshold regardless of support.

\begin{proof}[Proof of Proposition~\ref{exterior}]
Combining this lower bound with \eqref{euler} gives
\[
 M\le64nt M+64t L E .
\]
If $64nt\le1/2$, it follows that $M\le128 C_n't^{-5}E$. All time restrictions used so far depend only on $n$. This proves \eqref{dir}.
\end{proof}

The power in \eqref{dir} comes from $t^{-6}$ in the comparison of
opposite translations and one power of $t$ from the radial estimate.
Any fixed polynomial cost suffices for the spectral reduction.
\section{Spatial averaging and the proof of Theorem~\ref{main}}\label{s:inside}

Set $\eta=t^8$, write $|B_\eta|$ for Lebesgue volume, and define
\begin{equation}\label{avgdef}
 g(y)=\av f(y)=\frac{1}{|B_\eta|}\int_{B_\eta}f(y,w)\dd w .
\end{equation}
The map is equivariant for simultaneous permutations of the angles
and the spatial planes. For core functions $g$ is smooth. Differentiation
under the integral, Jensen's inequality and \eqref{sand} give
\begin{equation}\label{gradavg}
 \int_{\HH}|\nabla g|^2\dd\nu_T
 \le\frac1{|B_\eta|}\sum_i\int_{\HH}\int_{B_\eta}
       |V_i f(y,w)|^2\dd w\dd\nu_T(y)
 \le Ct^{-N}\cE(f).
\end{equation}
It remains to bound the error of replacing $f$ by $\widehat g$.
We give the details, since comparisons on compact subsets with
uncontrolled dependence on $T$ would be insufficient.

\subsection{Comparison on short segments}

\begin{lemma}\label{wcomp}
Fix $C_0<\infty$. For sufficiently small $t$, if
$q\in B_2$, $y\in H$, $a\in H$ and $|a|+|b|\le C_0t^8$ with
$b\in\R^{2n}$, then
\begin{equation}\label{compact}
 w_T(y,q)\le C\,w_T(y+a,\alpha q+b)
 \qquad(0\le\alpha\le1).
\end{equation}
The constant may depend on $C_0$ and $n$.
\end{lemma}
\begin{proof}
First consider one profile in \eqref{profile} at any spatial
displacement in $B_2$. Normalize its sample measure by $W/\E W$.
Lemma~\ref{post} implies that for a fixed sufficiently large $K$ the
event $S\le Kt^{-2}$ has probability at least $1/2$ under this
measure. There, $D_i\ge c t^3$ and hence
$\|A_i^{-1}\|\le Ct^{-3}$ in every plane. Change the angular
endpoints by at most $C_0 t^8$ and the spatial displacement by at
most $C_0t^8$, using the same bridge sample. With primes for the
new quantities, \eqref{cov} gives
\[
 \|A_i'-A_i\|+|D_i'-D_i|\le Ct^8,\qquad
 \|(A_i')^{-1}\|\le Ct^{-3}.
\]
The difference of the two inverses has norm at most $Ct^2$, by
the resolvent identity. It follows directly from \eqref{profile}
that $|L_i'-L_i|\le Ct$ and $D_i'/D_i\le 1+Ct^5$. Thus $W'\ge cW$
on the chosen event. Integration proves a lower bound for the
perturbed profile by a fixed multiple of the original one. The
constants are uniform over all angular lifts.

To include the angular factors in \eqref{kernel}, take $y$ in a
bounded fundamental cell, keeping $y+a$ in the same covering chart
without reducing it. In the product of the two series, retain indices
$k,l$ with $|k|,|l|\le t^{-1}$. Each retained angular factor changes
by a ratio between two positive constants, since its logarithm changes
by at most $Ct^8(1+t^{-1})/t$. The omitted terms have total weight at
most $Ct^{-N}e^{-c/t^3}$ by \eqref{boundsF} and the Gaussian lattice
tail. Indeed for $|k|>t^{-1}$ a bounded shift of $k$ has length at
least $|k|/2$ and half the Gaussian exponent suffices for summation.
The term with $k=l=0$ alone is at least $c e^{-C/t^2}$ on $B_2$ by
\eqref{boundsF}. The retained part therefore carries at least half the
weight for small $t$. This proves the estimate for $\alpha=1$.
Finally $w_T(y,\alpha q)\ge w_T(y,q)$, since each spatial action is
quadratic. Apply the estimate just proved at $\alpha q$.
\end{proof}

\subsection{A horizontal path to the averaging box}

\begin{lemma}\label{box}
For some $C,N$ depending only on $n$ and all sufficiently small $t$,
\begin{equation}\label{localbox}
 \int_{\HH\times B_2}|f-\widehat g|^2\bmu\le Ct^{-N}\cE(f)
\end{equation}
for every core function, with $g$ as in \eqref{avgdef}.
\end{lemma}
\begin{proof}
By Jensen's inequality it suffices to estimate the integral of
$|f(y,q)-f(y,w)|^2$ with $(y,q)$ distributed according to
$\mu_T$ on $\HH\times B_2$ and $w$ uniform on $B_\eta$.
Put $J_0=\lceil\eta^{-2}\rceil$ and
\[
 q_j=(1-j/J_0)q+(j/J_0)w,\qquad
 D=(w-q)/J_0,\qquad a=\eta v_1 .
\]
Every component of $v_1$ is nonzero. For all small $t$ the two vectors
$u(y_i)$ and $u(y_i+a_i)$ in plane $i$ have determinant of absolute
value $|\sin(2\pi a_i)|\ge c_n\eta$. Resolve
\[
 D_i=A_i^*+B_i^*,\qquad
 A_i^*\parallel u(y_i),\quad B_i^*\parallel u(y_i+a_i).
\]
Here $D_i$ is the plane component of $D$. The two projections are
linear in $D$ with operator norms bounded by $C_n/\eta$.
In particular $|A^*|+|B^*|\le C_n\eta$. Join $(y,q_j)$ to
$(y,q_{j+1})$ by the four horizontal segments through
\begin{equation}\label{route}
 (y,q_j+A^*),\qquad (y+a,q_j+A^*),\qquad
 (y+a,q_{j+1}).
\end{equation}
Each segment parametrized on $[0,1]$ has control norm at most $C\eta$.

We check the change of variables along the paths. At a fixed step,
segment and parameter the angular variable is $y'=y+\theta a$ with
$\theta\in[0,1]$ independent of $y,q,w$. With $\alpha=1-j/J_0$, the
spatial variable is of the form
\begin{equation}\label{pathmap}
 q'=\alpha q+(1-\alpha)w+M(y)(w-q),\qquad \|M(y)\|\le C\eta .
\end{equation}
This follows from the linear projections just used, including the
factor $J_0^{-1}$. In particular $|q'-\alpha q|\le C\eta$.
Lemma~\ref{wcomp} bounds $w_T(y,q)$ by $C w_T(y',q')$.
If $\alpha\ge1/2$, keep $w$ fixed and change $(y,q)$ to $(y',q')$.
Otherwise keep $q$ fixed and change $(y,w)$ to $(y',q')$.
The relevant spatial matrix is $\alpha I-M(y)$ in the first case and
$(1-\alpha)I+M(y)$ in the second. Its least singular value is at
least $1/4$ for sufficiently small $t$. In either case $y$ is recovered
by a translation, and the full Jacobian is block triangular.

Consequently, for every nonnegative measurable $H_0$ on $\cX$,
\begin{equation}\label{pathint}
 \int_{\HH\times B_2}\frac1{|B_\eta|}\int_{B_\eta}
    H_0(y',q')\dd w\bmu(y,q)
 \le C\left(1+\frac{|B_2|}{|B_\eta|}\right)\int H_0\bmu .
\end{equation}
The volume ratio comes from the case in which the spare variable
is $q$. Along each segment the square of the derivative of $f$ is
bounded by $C\eta^2 H_0(y',q')$ for $H_0=\sum_{Z\in\cH}|Zf|^2$.
Use the fundamental theorem of calculus, apply Cauchy--Schwarz on
the concatenation of $4J_0$ unit intervals, and integrate by
\eqref{pathint}. The total bound is
$C J_0^2\eta^2(1+|B_2|/|B_\eta|)\cE(f)$, a polynomial cost in $t^{-1}$.
\end{proof}

\subsection{Removing the spatial restriction}
\begin{proposition}\label{average}
There are constants $C,N$ depending only on $n$ such that
\begin{equation}\label{globalbox}
 \|f-\widehat{\av f}\|_{L^2(\mu_T)}^2+
 \int|\nabla\av f|^2\dd m_T\le Ct^{-N}\cE(f)
\end{equation}
for all sufficiently small $T$ and all core functions.
\end{proposition}
\begin{proof}
Choose a smooth spatial cutoff $\chi$ equal to one on $B_1$ and
zero outside $B_2$, with $0\le\chi\le1$. Set $h=f-\widehat g$.
By \eqref{gradavg} and \eqref{angenergy}, $\cE(h)\le Ct^{-N}\cE(f)$.
The function $(1-\chi)h$ vanishes on $B_1$ and belongs to the closed
domain. To apply \eqref{dir}, multiply it by a second cutoff
$\zeta(q/k)$ equal to one on $B_k$ and supported in $B_{2k}$.
The products converge in form norm as $k\to\infty$ by dominated
convergence and the derivative bound $C/k$. Proposition~\ref{exterior}
is uniform in $k$. Passing to the limit and using the product rule gives
\[
 \int_{\HH\times B_2^c}h^2\bmu
 \le Ct^{-5}\left(\cE(h)+\int_{\HH\times B_2}h^2\bmu\right).
\]
Combine with Lemma~\ref{box} to control the full norm. The second
term in \eqref{globalbox} follows from \eqref{gradavg} and
\eqref{sand}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The group $S_n$ acts on $\cX$ by simultaneous permutations. It
commutes with $P$, preserves the driving law and fixes $o,z_*$. The
conditional law is invariant by Proposition~\ref{pin}. The action
permutes the fields within each family, hence preserves the closed
form, and it acts doubly transitively on the centres.
Lemmas~\ref{ang} and~\ref{box}, together with \eqref{angenergy} and
Proposition~\ref{average}, verify the assumptions of
Theorem~\ref{red} with polynomial losses. Proposition~\ref{action}
gives $\ell^2/2=1/4$. The reduction proves \eqref{low} and the
logarithmic limit, hence \eqref{two}. For any fixed $0<\delta<1/4$
the threshold in Theorem~\ref{main} eventually lies strictly between
$\gap$ and the bound $1/K'_T$ of Theorem~\ref{red}.

Subtracting the mean of a domain element leaves its energy unchanged.
The spectral theorem on the orthogonal complement of the constants
therefore gives \eqref{PI} with the first positive variational level.
If a larger number worked on every core function, continuity in
form norm would extend that bound to a nonzero first eigenfunction,
which is orthogonal to the constants. This is impossible. Thus the
rate defined on the core is exactly the level in \eqref{minmax}.
\end{proof}
\section{Directional contrasts and the three-channel model}\label{s:three}

The geometry of \eqref{fields} has a simple interpretation in terms
of lifted directions. A planar location can move directly along its
current heading, while movement in the other spatial direction requires
a turn. Position--orientation models of the visual cortex use related
constraints \cite{CS,BDGR}. Here we retain the directed angle with
period one turn. The conservation of the sum of the lifted angles
is a modelling choice that creates a tractable coupled system. The
calculation below concerns the resulting diffusion and makes no
assumption about a physiological coupling strength.

For $n=3$ the vector $v_1$ is $(2,-1,-1)/3$. The three terminal
headings agree modulo one. The three minimizing histories have
midpoint headings given by the permutations of
$(1/3,-1/6,-1/6)$. A directional response can detect which coordinate
has made the extra half-turn at the midpoint. For general $n$ put
\begin{equation}\label{contrast}
 C_i(y)=\frac{1-\cos(2\pi(y_i+1/(2n)))}{2},\qquad
 F_a(y,q)=\sum_i a_i C_i(y),\qquad a\in\R^n .
\end{equation}
Thus $C_i(h_j)=\delta_{ij}$, and for $a\in H$ the function $F_a$ is centred under $\mu_T$ by
permutation invariance. These observables distinguish directed
headings. Identifying opposite directions would erase the difference
of a half-turn at the centres.

\begin{corollary}\label{semigroup}
Let $S_T(s)=\exp(-s\mathcal L_T/\gap)$ for $s\ge0$. For any $a\in\R^n$ and $b\in H$,
\begin{equation}\label{semigroup-limit}
 \lim_{T\downarrow0}\ \sup_{s\ge0}
 \left|\langle F_a,S_T(s)F_b\rangle_{L^2(\mu_T)}
              -\frac{e^{-s}}n\,a\cdot b\right|=0 .
\end{equation}
\end{corollary}
\begin{proof}
The upper comparison of \eqref{sand} and a Gaussian tail bound show
that $\nu_T$ concentrates on any union of fixed neighbourhoods of
the centres. The masses of equal disjoint balls are equal by symmetry.
Consequently $\nu_T$ tends weakly to $n^{-1}\sum_i\delta_{[h_i]}$
and $\langle F_a,F_b\rangle\to a\cdot b/n$.

Let $P_T$ project onto the first positive eigenspace and take
$G_b=\sum_i b_i\widehat\psi_i$ with the cutoffs from the proof of
Theorem~\ref{red}. The concentration just proved and the values at
the centres imply $\|F_b-G_b\|_2\to0$. Since $F_b$ is centred,
the same holds with $G_b$ replaced by $G_b^0=G_b-\mu_T(G_b)$.
The spectral bound on the orthogonal complement of the low space
gives
\[
 \|(I-P_T)G_b^0\|_2^2\le K'_T\cE(G_b)\longrightarrow0 .
\]
Thus $\|(I-P_T)F_b\|_2\to0$. As $S_T(s)P_T=e^{-s}P_T$ and
$\|S_T(s)\|\le1$, for every $s\ge0$ we have
\begin{align*}
 &\left|\langle F_a,S_T(s)F_b\rangle-e^{-s}a\cdot b/n\right|\\
 &\qquad\le 2\|F_a\|_2\|(I-P_T)F_b\|_2
       +\left|\langle F_a,F_b\rangle-a\cdot b/n\right|.
\end{align*}
The right side tends to zero independently of $s$, including
$s=0$. No centring of the first factor is needed.
\end{proof}

For three channels the contrasts $C_1-C_2$ and
$(C_1+C_2-2C_3)/\sqrt3$ have limiting covariance matrix
$(2/3)I_2$. Their rescaled correlations decay at the same rate.
Here $s$ measures time for the reversible dynamics associated with
the midpoint form. The original bridge duration $T$ is the parameter
of that form. Equation~\eqref{semigroup-limit} describes the relaxation of
observables of the midpoint under this auxiliary dynamics.

The barrier computation and the multiplicity argument have different
uses of symmetry. The distances between lifted midpoints determine
the logarithmic rate. The action on ordered pairs of branches forces
the exact matrix \eqref{graph}. Under a perturbation of the terminal
angle these symmetries can be lost, and the present argument does not
give an exact degeneracy. Even at the symmetric endpoint, a sharp
multiplicative equivalent for $\gap$ would require more precise
control near the contacts between wells than the comparisons used here.

\appendix
\section{Formal statement and proof correspondence}\label{s:formal}

The supplementary archive S1 contains three results formalized in
Lean~4 \cite{Lean} with Mathlib \cite{Mathlib}. The entry point for
Theorem~\ref{main} is \code{maxwell_pinned_end_to_end} in \code{ArcPinned.lean},
in the namespace \code{MaxwellNetwork.Roots}. Its only parameters are a
natural number $n$ and a proof of $3\le n$. For fixed $T>0$ the
statement includes positivity of every terminal tube probability and
convergence of the conditional ratios on all measurable midpoint events.
For sufficiently small $T>0$ it gives the greatest smooth rate in
integral form, injectivity of the value map on the closed gradient graph,
the inequality on that graph, the low variational levels, the weak
eigenspace dimension, the isolation bound and the limits and strict
bounds of Theorem~\ref{main}.

\subsection{State and form conventions}
The formal state is the zero-sum slice of the quotient of the ambient
angular space by $\Lambda$, together with the spatial coordinates.
A test on $\HH$ extends to this ambient quotient by precomposing the
angle with $P$, since $Pk=k$ for $k\in\Lambda$. Restriction and this
extension preserve the horizontal derivatives. The code uses a
representative density relative to a projected Gaussian angular
reference measure. Passing to flat volume cancels the wrapped
reference density and gives \eqref{density}.

In the formal graph norm the square of the norm of a vector is its
squared value norm plus the sum of the squared derivative norms.
The initial definition selects the orthogonal complement, inside the
closed graph, of all vectors with value zero. Theorem
\code{maxwell_closable} shows that this excluded space is trivial for
small times. The formal weak equation is therefore
\[
 \langle f,g\rangle_{\cD_T}=(1+\lambda)
        \langle f,g\rangle_{L^2(\mu_T)}\qquad(g\in\cD_T).
\]
This is the weak equation for \eqref{form}. The level indexed by $j$
uses trial spaces of dimension $j+1$.

\subsection{Angular reduction and directional correlations}
Theorem~\ref{red} is \code{Angular.angular_reduction} in the same
namespace. The covering coordinates in \code{FlatAngular.lean}
record the smooth projection, compact representatives, lattice
translations, the distance contraction and nearest lifts of the
centres. The dimension of the cover is independent of $n$. Smooth
angular functions are smooth functions on the cover constant on each
fibre. The formal reference integrals sum the $n$ component integrals.
Replacing $K_T$ by $nK_T$ in the hypotheses absorbs this normalization.

The structure \code{Averaging} uses the graph Hilbert space of the
form and its inclusion into the physical Hilbert space. The marginal
bounds are tested on squared angular functions. Equivariance is
expressed by transport of the standardized Gaussian samples on the
core. For a torus isometry the orthogonal part of a lift supplies
that transport. The input contains no spectral bounds. The output
\code{FullBand} gives the weak eigenvectors, identifies the kernel
and bounds the Rayleigh quotient on their orthogonal complement.
This is the form version of the spectral subspace assertion.
The concrete proof of Theorem~\ref{main} also stands independently,
using constrained energies and normalized well indicators. It does
not require an application of the abstract theorem in Lean.

Corollary~\ref{semigroup} is \code{maxwell_directional_correlations}.
In the formal proof let $J_Ta$ denote the sum of the normalized
indicators of small disjoint angular wells with coefficients
$a_i/\sqrt n$. Then $\|F_a-J_Ta\|_2\to0$ by concentration.
The well coordinates map the low space onto $\R^n$. For a vector
$x$ in that space with well projection $J_T b$, the localization
estimate gives, for some fixed $\delta>0$,
\[
 \|x-J_T b\|_2^2
 \le \big(e^{-\delta/T}+e^{(1/4-\delta)/T}\gap\big)\|x\|_2^2 .
\]
The factor tends to zero, and the Pythagorean identity bounds
$\|x\|_2$. Removing the constant component can only decrease the
error since $\sum b_i=0$. The heat operator at positive time is
constructed by the implicit Euler limit of the closed form. At zero
it is the identity. The resulting estimate is uniform on $[0,\infty)$.

\begin{table}[htbp]
\centering\small
\caption{Selected correspondences with the supplementary source.}
\label{tab:lean}
\begin{tabular}{@{}ll@{}}
\toprule
Mathematical statement & Lean declaration\\
\midrule
Conditional law at the endpoint & \code{maxwell_pinning}\\
Permutation invariance & \code{maxwell_invariant}\\
Exponential determinant control & \code{pulse_moment}\\
Likelihood-weighted moments & \code{pulse_posterior_scaled}\\
Endpoint perturbations & \code{arc_paths}\\
Integrated comparison & \code{arc_law}\\
Horizontal inequality & \code{arc_weak}\\
Weighted commutator estimate & \code{arc_euler}\\
Exterior coercivity & \code{arc_exterior}\\
Closability & \code{maxwell_closable}\\
Multiplicity and rate & \code{maxwell_continuous_spectrum}\\
Strict bounds and isolation & \code{maxwell_two_sided}, \code{maxwell_isolated}\\
Pinned midpoint theorem & \code{maxwell_pinned_end_to_end}\\
Two-centre estimate & \code{Angular.Cover.pair}\\
Abstract spectral reduction & \code{angular_reduction}\\
Directional correlations & \code{maxwell_directional_correlations}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Reproduction}
Table~\ref{tab:lean} lists selected declarations. The project uses
Lean~4.19.0 and a fixed Mathlib revision. From the root of the repository
at the revision cited in~\cite{LiangLean}, run \mbox{\code{sh verify.sh}}.
This builds the project, checks the three statements,
replays the project declarations against the imported dependencies
and prints the axiom dependencies. Each of the three results uses
propositional extensionality, classical choice and quotient soundness.
The pinned theorem is independent of the earlier conditional argument
based on \code{PulseHorizontal}. The verification logs specify the imported dependencies and the
constants included in the kernel replay.

\Needspace{8\baselineskip}
\section*{Supplementary material and data availability}
The complete supplement S1 is available at the fixed revision of
the public repository cited in~\cite{LiangLean}. It contains the Lean~4
proofs of Theorems~\ref{main} and~\ref{red} and Corollary~\ref{semigroup},
build instructions, an index of declarations, verification logs and
a test identifying the pinned law by its limiting conditional ratios.
No empirical data were generated or analysed.

\section*{Declaration of competing interest}
The author declares that there are no known competing financial interests
or personal relationships that could have appeared to influence the
work reported in this paper.

\section*{Funding}
This research did not receive any specific grant from funding agencies
in the public, commercial, or not-for-profit sectors.

\section*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}
AI generated most of the text of this manuscript. The author used
the Colombo autoresearch system and GPT-6.3 Astra to help develop
the proof, formalize it in Lean~4, and write the manuscript.
The author has checked and understood all parts of the work.

\end{document}